\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Domatic numbers in an infinite family of folded cubes},pdfauthor={},pdflang={en-CA}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F_2}
\newcommand{\one}{\boldsymbol 1}
\newcommand{\E}{\mathbb E}
\begin{document}
\begin{center}
{\LARGE\bfseries Domatic numbers in an infinite family of folded cubes\par}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000021}{\underline{Proofs and People project P000021}} to join the team or volunteer to coordinate it.\par}\medskip

\noindent{\small\textbf{AI-generated working draft.} ChatGPT wrote all of the mathematical text. This project is offered through \href{https://proofsandpeople.org/}{\underline{Proofs \& People}} for independent verification. Researchers who verify, develop and rewrite the argument are invited to become the co-authors of any resulting publication. The research prompts were on 8 November 2026, Pacific time.}

\section{The question and the result}
For a graph $G$, the \emph{closed neighbourhood} $N_G[x]$ consists of $x$ and its neighbours. A set $D\subseteq V(G)$ is \emph{dominating} if it meets every closed neighbourhood. The \emph{domatic number} $d(G)$ is the largest number of classes in a partition of $V(G)$ into dominating sets~\cite{CH}. Equivalently, it is the largest number of colours one can assign to the vertices so that every closed neighbourhood contains every colour. Vertices of the same colour may be adjacent. In a hypercube each colour class is thus a binary covering code of radius one~\cite{Ostergard}.

The ordinary cube $Q_m$ has vertex set $\F^m$, with an edge between binary vectors differing in one coordinate. The antipode of $x$ is $\bar x=x+\one$, obtained by flipping every bit. Following Havel~\cite{Havel}, write $R_n$ for the graph obtained from $Q_n$ by adding an edge between each pair of antipodes. Havel calls $R_n$ the \emph{$n$-cube with diagonals}. It is also the quotient of $Q_{n+1}$ by antipodal pairs, which explains the dimension shift in the following question.

\medskip
\noindent\textbf{Havel's question} \cite[Section~4, Question~2, p.~114]{Havel}.
Does $d(R_n)=d(Q_{n+1})$ hold for every $n\ge2$?
\medskip

Havel proved $d(R_n)\le d(Q_{n+1})$ by lifting a colouring through the quotient~\cite[Proposition~3]{Havel}. Equivalently, his question asks whether an optimal domatic colouring of $Q_{n+1}$ can always be chosen to give each antipodal pair the same colour. The following theorem answers the question for the family $n=2^r$, $r\ge2$.

\begin{theorem}\label{th:main}
For each $r\ge2$,
\[
                 d(R_{2^r})=d(Q_{2^r+1})=2^r .
\]
More generally, the following two bounds hold.
\begin{enumerate}
\item\label{it:cube} If $m\ge5$ and $m\equiv1\pmod4$, then $d(Q_m)\le m-1$.
\item\label{it:folded} If $n$ is a positive multiple of four, then $d(R_n)\le n$, with equality if and only if $n$ is a power of two.
\end{enumerate}
\end{theorem}

\paragraph{Position among known results.}
Zelinka~\cite{Zelinka} proved $d(Q_{2^r-1})=d(Q_{2^r})=2^r$ for $r\ge1$. Havel~\cite[Proposition~4]{Havel} proved $d(R_{2^r-2})=d(R_{2^r-1})=2^r$ for $r\ge2$ and recorded $d(R_4)=d(Q_5)=4$. The case $n=8$ of Theorem~\ref{th:main} also follows from earlier values: $Q_8$ is a spanning subgraph of $R_8$, and $d(Q_8)=d(Q_9)=8$~\cite[Table~1 of the preprint]{FR}. Thus $8=d(Q_8)\le d(R_8)\le d(Q_9)=8$.

At $n=16$ there was a genuine numerical gap. Table~1 of Francis and Rajendraprasad's preprint~\cite{FR} lists $16\le d(Q_{17})\le17$. Theorem~\ref{th:main} rules out 17 and gives $d(R_{16})=d(Q_{17})=16$. For $Q_{13}$ it narrows the range $10$--$13$ in the same table to $10$--$12$. For multiples of four that are not powers of two the theorem gives $d(R_n)\le n-1$; comparison with the exact value of $d(Q_{n+1})$ is still needed to answer Havel's question there. \"Osterg\aa rd proved the ordinary-cube asymptotic $d(Q_m)\sim m$~\cite{Ostergard}. The obstruction below distinguishes consecutive integer values.

\section{An obstruction on the ordinary cube}
If a closed neighbourhood of $Q_m$ sees all $m$ colours, then its $m+1$ vertices use exactly one colour twice. This fixes the sum of the squared colour counts at every vertex. We show that when $m\equiv1\pmod4$, the antipodally even component of each colour class forces a larger sum than this local count allows.

Use uniform probability on $\F^m$ and put $M=m+1$. For a real function $f$ write $\|f\|_2^2=\E_x f(x)^2$. Define the closed-neighbourhood sum and the antipodal projection by
\[
 Tf(x)=\sum_{y\in N_{Q_m}[x]}f(y),\qquad
 P_+f(x)=\tfrac12\bigl(f(x)+f(\bar x)\bigr).
\]
\begin{lemma}\label{lem:energy}
Suppose $m\equiv1\pmod4$. For every $f:\F^m\to\mathbb R$ of mean $p$,
\[
          \|Tf\|_2^2\ \ge\ (M^2-4)p^2+4\|P_+f\|_2^2 .
\]
If $f$ is an indicator, then $\|P_+f\|_2^2\ge p/2$.
\end{lemma}
\begin{proof}
The Walsh characters $w_S(x)=(-1)^{\sum_{j\in S}x_j}$ for $S\subseteq[m]$ form an orthonormal basis. The usual cube diagonalization~\cite[Section~12.2]{Spielman} gives $Tw_S=(M-2|S|)w_S$: flipping a coordinate changes the sign exactly for coordinates in $S$. Also $w_S(\bar x)=(-1)^{|S|}w_S(x)$, so $P_+$ keeps exactly the terms with $|S|$ even. On these terms the eigenvalues are congruent to $2$ modulo four, and hence have absolute value at least $2$. The constant character has eigenvalue $M$ and coefficient $p$. Keeping its full contribution and bounding the other even terms by Parseval gives
\[
 \|Tf\|_2^2\ge M^2p^2+4(\|P_+f\|_2^2-p^2).
\]
For an indicator, squaring the definition of $P_+$ and averaging gives
$\|P_+f\|_2^2=(p+\E_x f(x)f(\bar x))/2\ge p/2$.
\end{proof}

\begin{proof}[Proof of the ordinary-cube bound]
If there were at least $m$ domatic classes, merging classes would give exactly $m$. Write $f_i$ for the indicator of class $i$ and $p_i$ for its density. At any $x$ the values $Tf_i(x)$ consist of one 2 and $m-1$ ones. Consequently $\sum_i\|Tf_i\|_2^2=m+3$. Lemma~\ref{lem:energy}, $\sum_i p_i=1$, and Cauchy--Schwarz now imply
\[
  m+3\ \ge\ (M^2-4)\sum_i p_i^2+2\sum_i p_i
       \ \ge\ \frac{M^2-4}{m}+2=m+4-\frac3m.
\]
This is impossible for $m\ge5$.
\end{proof}

\section{The folded cube and the equality case}
For $x\in\F^n$ and $b\in\F$, define $\pi(x,b)=x+b\one$. The two vertices in each fibre of $\pi:Q_{n+1}\to R_n$ are antipodes. Flipping one of the first $n$ coordinates changes that coordinate of $\pi(x,b)$; flipping $b$ moves to its antipode. For $n\ge2$ these are $n+1$ distinct neighbours. Thus $\pi$ maps each closed neighbourhood bijectively onto a closed neighbourhood. Pulling a colouring back along $\pi$ proves Havel's inequality, and an antipodally invariant colouring descends along $\pi$~\cite[Proposition~3]{Havel}.

\begin{proof}[Proof of the folded-cube bound and the exact values]
Take $4\mid n$, $n\ge4$, and put $m=n+1$. The ordinary-cube bound gives $d(R_n)\le d(Q_m)\le n$. Suppose $R_n$ has a domatic partition into $k=n$ classes. Lift its indicators $f_1,\ldots,f_k$ to $Q_m$; they satisfy $P_+f_i=f_i$. Each closed neighbourhood now has $M=k+2$ vertices. Its colour counts are positive and sum to $k+2$. The largest possible sum of their squares is $k+8$, attained when one colour occurs three times and the others once. Applying the lemma to these invariant indicators, for which $\|P_+f_i\|_2^2=p_i$, gives
\[
 k+8\ \ge\ \sum_i\|Tf_i\|_2^2
 \ \ge\ (M^2-4)\sum_i p_i^2+4
 \ \ge\ \frac{M^2-4}{k}+4=k+8.
\]
Equality in Cauchy--Schwarz forces $p_1=\dots=p_k=1/k$. The fibres of $\pi$ all have size two, so each colour class downstairs has size $2^n/k$. Hence $n=k$ divides $2^n$, forcing $n$ to be a power of two.

Conversely, let $n=2^r$, $r\ge2$. Zelinka's result $d(Q_n)=n$ already supplies the required lower bound. Here is the Hamming-code construction explicitly~\cite{Hamming,Zelinka,Havel}. Index the $n$ coordinates by $a\in\F^r$ and give $x$ the colour
\[
                         c(x)=\sum_{a\in\F^r}x_a a\quad\text{in }\F^r.
\]
Flipping coordinate $a$ changes the colour by $a$. Every closed neighbourhood of $Q_n$ therefore contains all $n$ colours. The same colouring works in $R_n$ since adding edges preserves domination. It lifts to $Q_{n+1}$ by $\pi$. Together with the upper bound this gives $d(R_n)=d(Q_{n+1})=n$.
\end{proof}

\end{document}